\documentclass[11pt,oneside]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\spanlin}{\operatorname{span}}
\newcommand{\dd}{\,d}
\newcommand{\iu}{\mathrm i}
\newcommand{\oo}{\mathcal G}
\newcommand{\unit}{\mathbb T}
\allowdisplaybreaks[1]

\title[Renormings of Hilbert spaces with no Auerbach basis]
{Renormings of Hilbert spaces with no Auerbach basis}
\subjclass[2020]{46B15, 46B20, 46C05}
\keywords{Auerbach system, Markushevich basis, Hilbert space, uniform convexity, uniform smoothness}
\date{}
\author{Ran Xu}
\address[Ran Xu]{Institute for Advanced Study in Mathematics,
  Harbin Institute of Technology, Harbin 150001, China}
\email{xxurann@stu.hit.edu.cn}

\begin{document}

\begin{abstract}
We strengthen the negative answer to the Auerbach basis
problem posed by Banach in 1932.
We prove that every separable infinite-dimensional Hilbert
space (real or complex) admits an equivalent norm, arbitrarily
close to its original norm, which is uniformly convex,
uniformly smooth and real analytic outside the origin,
but admits no complete Auerbach system.
In particular, the nonexistence of an Auerbach basis occurs
even in superreflexive Banach spaces.
Our results resolve all three questions left open by
Cucimacra (2026) after his negative solution to the
Auerbach basis problem.

\end{abstract}

\maketitle

\section{Introduction}

Throughout the paper, \(\F=\R\) or \(\C\), and \(\mathbb N=\{1,2,\ldots\}\).
Let \(X\) be a separable infinite-dimensional Banach space over \(\F\).
A system \((x_i,f_i)_{i\in\mathbb N}\) in \(X\times X^*\) is called
\emph{biorthogonal} if
\[
 f_i(x_j)=\delta_{ij},\qquad \forall i,j\in\mathbb N.
\]
A biorthogonal system is \emph{complete} (or \emph{fundamental}) if
\(\overline{\spanlin\{x_i:i\in\mathbb N\}}=X\), and \emph{total} if
\(\bigcap_{i\in\mathbb N}\ker f_i=\{0\}\). A complete and total
biorthogonal system is called a \emph{Markushevich basis} (or \(M\)-basis).
A biorthogonal system is called an \emph{Auerbach system} if
\[
 \norm{x_i}_X=\norm{f_i}_{X^*}=1,\qquad \forall i\in\mathbb N.
\]
An Auerbach system which is complete and total is called an
\emph{Auerbach basis}. If \(p\) is an equivalent norm on \(X\), we denote
its dual norm by \(p^*\).

In finite-dimensional Banach spaces, the existence of an Auerbach basis
is a classical result due to H.~Auerbach. In his 1932 monograph,
Banach \cite[Remarks to Chapter VII, \S~1]{Banach} asked whether every
separable Banach space admits a normalized complete biorthogonal system.
In the terminology adopted above, Banach's question asks whether every
separable Banach space admits an Auerbach basis, since his definition of
completeness requires both the vector and functional families to be total
in the corresponding duality.

The existence of an \(M\)-basis in every separable Banach space was proved
by Markushevich \cite{Mark}. Ovsepian and Pe\l czy\'nski \cite{OP}
subsequently proved that an \(M\)-basis can be chosen with
\[
 \sup_{i\in\mathbb N}\norm{x_i}_X\norm{f_i}_{X^*}<\infty.
\]
Pe\l czy\'nski \cite{Pel} and Plichko \cite{Pli} established the following
sharper conclusion. For every \(\varepsilon>0\), every separable
infinite-dimensional Banach space admits an \(M\)-basis satisfying
\begin{equation}\label{almost}
 1\le \norm{x_i}_X\norm{f_i}_{X^*}\le 1+\varepsilon,
 \qquad \forall i\in\mathbb N.
\end{equation}
Vershynin \cite{Ver} refined \eqref{almost} by allowing the error to vary
with \(i\). In particular, the upper bound \(1+\varepsilon\) can be replaced
by \(1+\varepsilon_i\) for any sequence \((\varepsilon_i)_{i\in\mathbb N}\)
of positive numbers satisfying \(\sum_{i=1}^{\infty}\varepsilon_i^2=\infty\).
More recently, Randrianantoanina, Wojciechowski and Zatitskii \cite{RWZ}
proved that, for a fixed sequence of bounds \((1+\varepsilon_i)_{i\in\mathbb N}\),
every \((1+\varepsilon_i)\)-bounded \(M\)-basis of a
separable Hilbert space is a Riesz basis precisely when
\(\sum_{i=1}^{\infty}\varepsilon_i<\infty\). Related constructions of almost
Auerbach systems were obtained by Tselishchev \cite{Tse}. The question whether one can take
\(\varepsilon=0\) in \eqref{almost} is precisely the Auerbach basis
problem for separable Banach spaces.

A useful consequence of \eqref{almost} is that any separable Banach
space can be renormed, by an arbitrarily small change of its norm, to
admit an Auerbach basis. Indeed, for an \(M\)-basis as in \eqref{almost},
we may normalize the vectors so that \(\norm{x_i}_X=1\) for every
\(i\in\mathbb N\). The formula
\begin{equation}\label{positive-renorm}
 p(x)=\max\left\{\norm{x}_X,\ \sup_{i\in\mathbb N}|f_i(x)|\right\},
 \qquad \forall x\in X,
\end{equation}
defines a norm satisfying \(\norm{x}_X\le p(x)\le(1+\varepsilon)\norm{x}_X\)
for every \(x\in X\). By biorthogonality,
\[
 p(x_i)=\max\left\{1,\ \sup_{j\in\mathbb N}|\delta_{ij}|\right\}=1,
 \qquad \forall i\in\mathbb N.
\]
Since \(|f_i(x)|\le p(x)\) for every \(x\in X\) and \(f_i(x_i)=1\),
we obtain \(p^*(f_i)=1\) for every \(i\in\mathbb N\). Thus the same
\(M\)-basis is an Auerbach basis for \((X,p)\).

In a December 2026 preprint, Cucimacra \cite{C} gave a negative answer
to the Auerbach basis problem by constructing an equivalent norm on
the real space \(c_0\) for which there is no complete Auerbach system.
The concrete counterexample is also accompanied by a Lean formalization.
More generally, \cite[Corollary~1.2]{C} establishes the existence of such
a renorming for every real separable Banach space containing an
isomorphic copy of \(c_0\). Under the hypotheses of
\cite[Theorem~1.1]{C}, the construction gives an equivalent strictly
convex norm with upper equivalence bound \(2+\varepsilon\).
The construction makes essential use of a subspace of the dual that
has no nonzero intersection with the linear span of the
norm-attaining functionals. In a reflexive space every continuous
linear functional attains its norm on the closed unit ball, by weak
compactness. Consequently the method leaves the reflexive case open.
Cucimacra explicitly posed the following questions in
\cite[Remarks~5.2 and~5.3]{C}.

\begin{itemize}
\item Does every separable reflexive Banach space admit an Auerbach basis?
\item Does every equivalent norm on \(\ell_2\) admit an Auerbach basis?
\item For every \(\varepsilon>0\), is there a norm \(p\) on \(c_0\)
satisfying
\[
 \norm{x}_{c_0}\le p(x)\le(1+\varepsilon)\norm{x}_{c_0},
 \qquad \forall x\in c_0,
\]
for which \((c_0,p)\) has no Auerbach basis?
\end{itemize}

The main result of this paper answers all three questions. In particular,
the obstruction to the existence of an Auerbach basis occurs even in
spaces isomorphic to a Hilbert space and can occur under arbitrarily small
changes of the Hilbert norm.

\begin{theorem}\label{main}
Let \(\varepsilon>0\).
\begin{enumerate}
\item[\textup{(i)}] Every infinite-dimensional separable real or complex
Hilbert space \(H\) admits an equivalent norm \(p\) satisfying
\[
 \norm{x}_H\le p(x)\le(1+\varepsilon)\norm{x}_H,
 \qquad \forall x\in H,
\]
such that \((H,p)\) admits no complete Auerbach system. Moreover, \(p\) may
be chosen uniformly convex, uniformly smooth and real analytic on
\(H\setminus\{0\}\), where analyticity is understood over \(\R\).
\item[\textup{(ii)}] There exists a strictly convex norm \(p\) on the real
or complex space \(c_0\) satisfying
\[
 \norm{x}_{c_0}\le p(x)\le(1+\varepsilon)\norm{x}_{c_0},
 \qquad \forall x\in c_0,
\]
such that \((c_0,p)\) admits no complete Auerbach system.
\end{enumerate}
\end{theorem}

Theorem~\ref{main}\textup{(i)} gives a negative answer to the Auerbach basis
problem even within the class of superreflexive Banach spaces with uniformly
convex and uniformly smooth norms. The conclusion holds with an arbitrarily
small multiplicative change of the usual norm on \(\ell_2\).
It also proves nonexistence under the weaker assumption that the
vectors alone have dense span. Theorem~\ref{main}\textup{(ii)} improves
the equivalence bound in the counterexample on \(c_0\) to \(1+\varepsilon\)
for every \(\varepsilon>0\), and the construction applies to complex spaces
as well.

Combined with \eqref{almost}, Theorem~\ref{main} shows that for each of our
renormed spaces \(X\) one has
\[
 \inf\left\{
 \sup_{i\in\mathbb N}\norm{x_i}_X\norm{f_i}_{X^*}:
 (x_i,f_i)_{i\in\mathbb N}\text{ is an \(M\)-basis of }X
 \right\}=1,
\]
but the infimum is not attained. The preceding observation
\eqref{positive-renorm} also shows that norms admitting an Auerbach basis
and norms admitting no complete Auerbach system can both be found
arbitrarily close to the usual norms on \(\ell_2\) and \(c_0\).

The proof for Hilbert spaces uses a perturbation of the square of the
Hilbert norm. Biorthogonality for the new norm leads to a commutator
identity for a positive trace-class operator. We use a representation
of the corresponding integral kernel to obtain incompatible estimates.
The proof on \(c_0\) is elementary and uses the behavior of the supremum
norm under changes in sufficiently late coordinates.

\section{A representation lemma}

Throughout the proof, inner products are linear in the first variable.
For a probability measure \(\mu\) on \((-1,1)\) and a separable Hilbert
space \(\oo\), we denote the space of square-integrable \(\oo\)-valued
functions by \(L_2(\mu;\oo)\). In the scalar case we write \(L_2(\mu)\).

The following lemma is related to the classical integral representation
of operator monotone functions due to L\"owner \cite{Loewner}
(see also \cite{H}). We need a version in which the divided difference
identity is given only almost everywhere and the functions are initially
assumed to be square integrable. For this reason, we include a proof
based on the spectral theorem for unitary operators.

\begin{lemma}\label{representation}
Let \(\mu\) be an absolutely continuous probability measure on \((-1,1)\)
whose density has a positive lower bound on each compact subinterval.
Let \(\oo\) be a separable Hilbert space,
\(k\in L_2(\mu;\oo)\) and \(h\in L_2(\mu)\). Suppose that
\begin{equation}\label{kernel-hyp}
 (s-t)\ip{k(s)}{k(t)}_{\oo}=h(s)-\overline{h(t)}
 \qquad\text{for \(\mu\times\mu\)-a.e. }(s,t)\in(-1,1)^2.
\end{equation}
Then, after an isometric embedding of \(\oo\) into a possibly larger
complex Hilbert space \(\mathcal K\), there exist a self-adjoint contraction
\(R\in B(\mathcal K)\), a vector \(\xi\in\mathcal K\) and a real number \(c\)
such that
\begin{equation}\label{rep}
 k(s)=(I-sR)^{-1}\xi,\qquad
 h(s)=c+s\ip{k(s)}{\xi}_{\mathcal K}
 \qquad\text{for \(\mu\)-a.e. }s\in(-1,1).
\end{equation}
In the real case, we regard \(\oo\) as a real subspace of \(\mathcal K\)
obtained by complexification followed by the isometric embedding.
\end{lemma}

\begin{proof}
We first complexify \(\oo\), if necessary. Fix measurable representatives
of \(k,h\). Let \(\nu_0\) be the distribution of the map
\(s\mapsto(s,k(s),h(s))\) on the separable metric space
\((-1,1)\times\oo\times\C\). The support of \(\nu_0\) has full
\(\nu_0\)-measure. Since the function
\[
 ((s,u,z),(t,w,z'))\longmapsto
 (s-t)\ip{u}{w}_{\oo}-z+\overline{z'}
\]
is continuous and vanishes \(\nu_0\times\nu_0\)-almost everywhere by
\eqref{kernel-hyp}, it vanishes on
\(\operatorname{supp}(\nu_0)\times\operatorname{supp}(\nu_0)\).
Thus there is a measurable set \(E\subseteq(-1,1)\) with \(\mu(E)=1\)
such that
\begin{align}
 (s-t)\ip{k(s)}{k(t)}_{\oo}
   &=h(s)-\overline{h(t)}, && \forall s,t\in E, \notag\\
 h(s)&=\overline{h(s)}, && \forall s\in E. \label{pointwise}
\end{align}

We construct a unitary operator for which the first identity in
\eqref{rep} follows from the spectral theorem. Fix \(a\in E\) and put
\[
 p_s=k(s)-k(a),\qquad z_s=(s-a)k(s),\qquad \forall s\in E.
\]
For every \(s,t\in E\), \eqref{pointwise} gives
\begin{align*}
 \ip{p_s}{z_t}_{\oo}-\ip{z_s}{p_t}_{\oo}
 &= (t-s)\ip{k(s)}{k(t)}_{\oo}
    -(t-a)\ip{k(a)}{k(t)}_{\oo}
    +(s-a)\ip{k(s)}{k(a)}_{\oo}\\
 &=h(t)-h(s)-h(t)+h(a)+h(s)-h(a)\\
 &=0.
\end{align*}
Consequently,
\[
 \ip{p_s+\iu z_s}{p_t+\iu z_t}_{\oo}
   =\ip{p_s-\iu z_s}{p_t-\iu z_t}_{\oo},
 \qquad \forall s,t\in E.
\]
Hence the linear map \(p_s+\iu z_s\mapsto p_s-\iu z_s\), \(s\in E\),
extends to an isometry between the closed linear spans of the respective
families. On adjoining an orthogonal copy of \(\ell_2\) to \(\oo\), both
orthogonal complements of the closed spans become separable and
infinite-dimensional. We may extend the isometry to a unitary operator
\(W\) on \(\mathcal K=\oo\oplus_2\ell_2\). The identity
\(W(p_s+\iu z_s)=p_s-\iu z_s\) gives
\begin{equation}\label{unit}
 \big((1+\iu(s-a))W-(1-\iu(s-a))I\big)k(s)
   =(W-I)k(a),\qquad \forall s\in E.
\end{equation}

Let
\[
 L=\overline{\spanlin\{W^j k(a):j\in\mathbb Z\}},
\]
and let \(P_L\) be the orthogonal projection onto \(L\).
Since \(L\) reduces \(W\), applying \(I-P_L\) to \eqref{unit} yields
\[
 W(I-P_L)k(s)
   =\frac{1-\iu(s-a)}{1+\iu(s-a)}(I-P_L)k(s),
 \qquad \forall s\in E.
\]
The numbers \((1-\iu(s-a))/(1+\iu(s-a))\) are distinct for distinct
\(s\in E\). Since a unitary operator on a separable Hilbert space has
at most countably many distinct eigenvalues and \(\mu\) has no atoms,
we have \(k(s)\in L\) for \(\mu\)-almost every \(s\in E\).
If \(k(a)=0\), then \(k=0\) almost everywhere and
\eqref{pointwise} shows that \(h\) is constant almost everywhere, so
\eqref{rep} holds with \(R=0\) and \(\xi=0\).

Suppose that \(k(a)\ne0\). By the cyclic spectral theorem,
\(W|_L\) is unitarily equivalent to multiplication by \(\zeta\) on
\(L_2(\unit,\nu)\), for some finite positive measure \(\nu\) on
\(\unit=\{\zeta\in\C:|\zeta|=1\}\), and \(k(a)\) corresponds to the
constant function \(1\). We use this identification in the remainder
of the proof. Put
\[
 \lambda(\zeta)=-\iu\frac{\zeta+1}{\zeta-1}\in\R,
 \qquad \forall\zeta\in\unit\setminus\{1\}.
\]
By \eqref{unit}, for \(\mu\)-almost every \(s\in E\setminus\{a\}\),
\begin{align*}
 [1-(s-a)\lambda(\zeta)]k(s)(\zeta)&=1,
       &&\text{for \(\nu\)-a.e. }\zeta\in\unit\setminus\{1\},\\
 k(s)(1)&=0, &&\text{if }\nu(\{1\})>0.
\end{align*}
In particular the denominator in the first equality is nonzero
\(\nu\)-almost everywhere for such \(s\). Tonelli's theorem gives
\begin{align*}
 \int_{\unit\setminus\{1\}}\int_{-1}^1
 \frac{\dd\mu(s)}{|1-(s-a)\lambda(\zeta)|^2}\dd\nu(\zeta)
 &=\int_{-1}^1\norm{k(s)}_{\mathcal K}^2\dd\mu(s)
 <\infty.
\end{align*}
If \(1-(s-a)\lambda(\zeta)\) has a zero in \((-1,1)\), the positive
lower bound on the density of \(\mu\) in a neighborhood of that zero
implies that the inner integral is infinite. Thus
\[
 -\frac{1}{1+a}\le \lambda(\zeta)\le\frac{1}{1-a},
 \qquad\text{for \(\nu\)-a.e. }\zeta\in\unit\setminus\{1\}.
\]
For \(\lambda\) in the indicated interval,
\[
 1+a\lambda\ge \frac{1}{1+|a|}>0,\qquad
 \left|\frac{\lambda}{1+a\lambda}\right|\le1.
\]
Let \(R|_L\) be multiplication by
\(\lambda(\zeta)/(1+a\lambda(\zeta))\), and let \(\xi\in L\)
correspond to the function \((1+a\lambda(\zeta))^{-1}\), setting both
functions equal to zero at \(\zeta=1\). Extend \(R\) by zero on \(L^\perp\).
Then \(R=R^*\) and \(\norm{R}_{B(\mathcal K)}\le1\). The factorization
\[
 1-(s-a)\lambda
   =(1+a\lambda)\left(1-s\frac{\lambda}{1+a\lambda}\right)
\]
gives \(k(s)=(I-sR)^{-1}\xi\) for \(\mu\)-almost every \(s\in E\).

Let \(E'\subseteq E\) be a set of full \(\mu\)-measure where this equality
holds. The density assumption guarantees that there is a sequence
\((s_j)_{j\in\mathbb N}\subseteq E'\setminus\{0\}\) with \(s_j\to0\).
Since \(\norm{R}_{B(\mathcal K)}\le1\),
\[
 \norm{k(s_j)-\xi}_{\mathcal K}
 \le\frac{|s_j|}{1-|s_j|}\norm{\xi}_{\mathcal K}
 \longrightarrow0.
\]
Fixing \(s\in E'\), we obtain from \eqref{pointwise}
\[
 h(s_j)=h(s)-(s-s_j)\ip{k(s)}{k(s_j)}_{\mathcal K}
 \longrightarrow h(s)-s\ip{k(s)}{\xi}_{\mathcal K}.
\]
The limit on the right is therefore independent of \(s\in E'\) and is
real by \eqref{pointwise}. Denoting the limit by \(c\) proves \eqref{rep}.
\end{proof}

\section{Proof of Theorem~\ref{main}\textup{(i)}}

We first establish two facts about the norm used in the construction.
The first concerns its convexity and smoothness. The second expresses
biorthogonality in terms of the original Hilbert space structure.

\begin{lemma}\label{normlemma}
Let \(H\) be a separable Hilbert space, let \(v\in H\) with
\(\norm{v}_H=1\), and let \(B=B^*\in B(H)\) with \(\norm{B}_{B(H)}\le1\).
For \(0<\alpha\le1/100\), set \(q(0)=0\) and
\begin{equation}\label{q}
 q(x)^2=\norm{x}_H^2+
 \alpha\frac{|\ip{x}{v}_H|^2\ip{Bx}{x}_H}{\norm{x}_H^2},
 \qquad \forall x\in H\setminus\{0\}.
\end{equation}
Then \(q\) is a uniformly convex and uniformly smooth norm on \(H\),
real analytic on \(H\setminus\{0\}\), and
\begin{equation}\label{bounds}
 (1-\alpha)\norm{x}_H^2\le q(x)^2\le(1+\alpha)\norm{x}_H^2,
 \qquad \forall x\in H.
\end{equation}
\end{lemma}

\begin{proof}
Write \(Q=q^2\). Since \(\norm{v}_H=1\) and \(\norm{B}_{B(H)}\le1\),
\[
 \left|\frac{|\ip{x}{v}_H|^2\ip{Bx}{x}_H}{\norm{x}_H^2}\right|
 \le\norm{x}_H^2,\qquad \forall x\in H\setminus\{0\},
\]
which proves \eqref{bounds}. The function \(Q\) is real analytic outside
zero. To prove convexity of \(Q\) and the asserted geometric properties,
it suffices to establish
\begin{equation}\label{Hessian}
 2(1-17\alpha)\norm{y}_H^2\le D^2Q(x)[y,y]
     \le 2(1+17\alpha)\norm{y}_H^2,
 \qquad \forall x\in H\setminus\{0\},\ y\in H .
\end{equation}
By the homogeneity of \(Q\), we may assume \(\norm{x}_H=\norm{y}_H=1\).
For real \(t\) close to zero,
\begin{align*}
 |\ip{x+ty}{v}_H|^2
 &=|\ip{x}{v}_H|^2+
 2t\re\!\left(\ip{y}{v}_H\overline{\ip{x}{v}_H}\right)
 +t^2|\ip{y}{v}_H|^2,\\
 \ip{B(x+ty)}{x+ty}_H
 &=\ip{Bx}{x}_H+2t\re\ip{Bx}{y}_H+t^2\ip{By}{y}_H,\\
 \norm{x+ty}_H^{-2}
 &=1-2t\re\ip{x}{y}_H+
   \big(4(\re\ip{x}{y}_H)^2-1\big)t^2+O(t^3).
\end{align*}
The absolute values of the coefficients of \(1,t,t^2\) in each of the
first two polynomials are bounded by \(1,2,1\), respectively. Their product
has corresponding bounds \(1,4,6\). The bounds in the last expansion
are \(1,2,3\). It follows from \eqref{q} that
\[
 |D^2Q(x)[y,y]-2|
 \le2\alpha(6+4\cdot2+3)=34\alpha,
\]
which gives \eqref{Hessian}.

On each real affine line not passing through zero, \eqref{Hessian}
implies convexity of the restrictions of
\[
 Q-(1-17\alpha)\norm{\cdot}_H^2
 \quad\text{and}\quad
 (1+17\alpha)\norm{\cdot}_H^2-Q.
\]
On each real line passing through zero, the restrictions are nonnegative
quadratic functions by homogeneity and \eqref{bounds}, hence are convex.
In particular \(Q\) is convex. Thus \(\{x\in H:Q(x)\le1\}\) is convex.
Since \(q\) is absolutely homogeneous and positive away from zero,
\(q\) is a norm. Midpoint convexity for the two functions above yields
\begin{equation}\label{midpoint}
 (1-17\alpha)\norm{y}_H^2
 \le\frac{Q(x+y)+Q(x-y)}{2}-Q(x)
 \le(1+17\alpha)\norm{y}_H^2,\qquad \forall x,y\in H .
\end{equation}
For \(x,y\in H\) with \(q(x)=q(y)=1\), the lower bound in
\eqref{midpoint} and \eqref{bounds} give
\[
 q\left(\frac{x+y}{2}\right)^2
 \le 1-\frac{1-17\alpha}{4(1+\alpha)}q(x-y)^2 .
\]
This proves uniform convexity. For every \(x,y\in H\) with \(q(x)=1\),
the upper bound in \eqref{midpoint} gives
\begin{align*}
 \frac{q(x+y)+q(x-y)}2
 &\le \left(\frac{Q(x+y)+Q(x-y)}2\right)^{1/2}\\
 &\le \left(1+\frac{1+17\alpha}{1-\alpha}q(y)^2\right)^{1/2}.
\end{align*}
Hence \(q\) is uniformly smooth. Finally, \(q\) is real analytic outside
zero by \eqref{q}, \eqref{bounds} and analyticity of the square root on
\((0,\infty)\).
\end{proof}

For \(a,b\in H\), let \(a\otimes b\) be the rank-one operator
\((a\otimes b)x=\ip{x}{b}_H a\) for \(x\in H\). We denote the usual trace
on positive trace-class operators on \(H\) by \(\tr\).

\begin{lemma}\label{commlemma}
Let \(H,v,B,\alpha,q\) be as in Lemma~\ref{normlemma}. Suppose that
\((H,q)\) admits a complete Auerbach system. Then there is a sequence
\((u_i)_{i\in\mathbb N}\subseteq H\) with \(\norm{u_i}_H=1\) and dense
linear span such that, setting
\[
 t_i=\ip{u_i}{v}_H\ge0,\qquad b_i=\ip{Bu_i}{u_i}_H,\qquad
 D_i=1+\alpha t_i^2 b_i,\qquad \forall i\in\mathbb N,
\]
the operator \(U:\ell_2\to H\), \(U(a)=\sum_{i=1}^\infty a_i u_i\),
\(a=(a_i)_{i\in\mathbb N}\in\ell_2\), is bounded and invertible, with
\begin{equation}\label{riesz}
 \tfrac12\norm{a}_{\ell_2}\le\norm{Ua}_H
       \le\sqrt2\norm{a}_{\ell_2},\qquad \forall a\in\ell_2 .
\end{equation}
Furthermore, the series
\begin{equation}\label{Ah}
 A=\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}u_i\otimes u_i,\qquad
 h=\sum_{i=1}^{\infty}\frac{b_i t_i}{D_i}u_i
\end{equation}
converge in trace norm and in \(H\), respectively, and satisfy
\begin{equation}\label{commutator}
 BA-AB=h\otimes v-v\otimes h,\qquad \tr A\ge\frac18 .
\end{equation}
\end{lemma}

\begin{proof}
Let \((x_i,f_i)_{i\in\mathbb N}\) be a complete Auerbach system for
\((H,q)\). Multiplying each \(x_i/\norm{x_i}_H\) by a suitable scalar of
modulus one, choose \(u_i\) so that \(\ip{u_i}{v}_H\ge0\). Define
\(t_i,b_i,D_i\) as in the statement. Then
\[
 0\le t_i\le1,\quad |b_i|\le1,\quad
 q(u_i)^2=D_i\in[1-\alpha,1+\alpha],
 \qquad \forall i\in\mathbb N.
\]
We first establish \eqref{riesz} from the derivative of \(q^2\).
Differentiating \eqref{q}, we obtain
\begin{align}
 \left.\frac12\frac{d}{ds}q(u_i+sy)^2\right|_{s=0}
   &=\re\ip{y}{g_i}_H,\qquad \forall i\in\mathbb N,\ y\in H, \notag\\
 g_i&=(1-\alpha t_i^2 b_i)u_i+\alpha t_i^2 Bu_i+\alpha b_i t_i v,
 \qquad \forall i\in\mathbb N. \label{grad}
\end{align}
For distinct \(i,j\in\mathbb N\), biorthogonality gives
\[
 q(u_i+z u_j)\ge |f_i(u_i+z u_j)|
       =|f_i(u_i)|=q(u_i),\qquad \forall z\in\F .
\]
Taking derivatives at \(z=0\) in real directions (both \(u_j\) and
\(\iu u_j\) in the complex case) gives
\(\ip{u_j}{g_i}_H=0\) when \(j\ne i\).
For \(j=i\) the formula in \eqref{grad} gives
\(\ip{u_i}{g_i}_H=1+\alpha t_i^2 b_i=D_i\). Thus
\begin{equation}\label{dual-grad}
 \ip{u_j}{g_i}_H=D_i\delta_{ij},\qquad \forall i,j\in\mathbb N .
\end{equation}

Let \(J\subseteq\mathbb N\) be a nonempty finite set and define
\(U_J,G_J\in B(\ell_2(J),H)\) by
\[
 U_J a=\sum_{i\in J}a_i u_i,\qquad
 G_J a=\sum_{i\in J}a_i g_i,\qquad \forall a\in\ell_2(J).
\]
It follows from \eqref{dual-grad} that
\(G_J^*U_J=\diag(D_i)_{i\in J}\). Also, by \eqref{grad}, for every \(a\in\ell_2(J)\),
\begin{align*}
 \alpha^{-1}(G_J-U_J)a
 &=-U_J((t_i^2 b_i a_i)_{i\in J})
   +BU_J((t_i^2a_i)_{i\in J})\\
 &\quad+\left(\sum_{i\in J}b_i t_i a_i\right)v .
\end{align*}
Since
\[
 \norm{(t_i)_{i\in J}}_{\ell_2(J)}
 =\norm{U_J^*v}_{\ell_2(J)}
 \le\norm{U_J}_{B(\ell_2(J),H)},
\]
and \(|b_i|,t_i\le1\) for \(i\in J\), we obtain
\begin{equation}\label{column}
 \norm{G_J-U_J}_{B(\ell_2(J),H)}
 \le3\alpha\norm{U_J}_{B(\ell_2(J),H)}.
\end{equation}
Consequently,
\begin{align*}
 \norm{U_J}_{B(\ell_2(J),H)}^2
 &=\norm{U_J^*U_J}_{B(\ell_2(J))}\\
 &\le\norm{G_J^*U_J}_{B(\ell_2(J))}
      +\norm{(U_J-G_J)^*U_J}_{B(\ell_2(J))}\\
 &\overset{\eqref{column}}{\le}
    1+\alpha+3\alpha\norm{U_J}_{B(\ell_2(J),H)}^2 .
\end{align*}
Hence \(\norm{U_J}_{B(\ell_2(J),H)}\le\sqrt2\).
For every \(a\in\ell_2(J)\), we also have
\begin{align*}
 (1-\alpha)\norm{a}_{\ell_2(J)}
 &\le\norm{G_J^*U_Ja}_{\ell_2(J)}\\
 &\overset{\eqref{column}}{\le}
 (1+3\alpha)\sqrt2\norm{U_Ja}_H .
\end{align*}
As \(0<\alpha\le1/100\), it follows that
\(\norm{U_Ja}_H\ge\tfrac12\norm{a}_{\ell_2(J)}\).
The bounds are uniform over all finite \(J\subseteq\mathbb N\).
Therefore \(U\) extends by continuity to \(\ell_2\) and satisfies
\eqref{riesz}. By \eqref{riesz}, \(U(\ell_2)\) is closed. Since
\(\overline{\spanlin\{u_i:i\in\mathbb N\}}=H\), the operator \(U\) is
invertible. Similarly \eqref{column} gives a bounded operator
\(G:\ell_2\to H\) with \(Ga=\sum_{i=1}^\infty a_i g_i\) for
\(a\in\ell_2\).

We now derive \eqref{commutator}. Since \(U^*v=(t_i)_{i\in\mathbb N}\)
belongs to \(\ell_2\) and \(D_i\ge1-\alpha\), we have
\[
 \sum_{i=1}^{\infty}\frac{t_i^2}{D_i}
 \le\frac{1}{1-\alpha}\norm{U^*v}_{\ell_2}^2<\infty,\qquad
 \sum_{i=1}^{\infty}\frac{b_i^2t_i^2}{D_i^2}
 \le\frac{1}{(1-\alpha)^2}\norm{U^*v}_{\ell_2}^2<\infty.
\]
As the positive rank-one operators \(u_i\otimes u_i\) have trace \(1\)
and \(U\) is bounded, the series in \eqref{Ah} converge in the stated
norms. In particular \(A\ge0\), and, using \eqref{riesz} and invertibility
of \(U\),
\begin{equation}\label{trace}
 \tr A=\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}
 \ge\frac{1}{1+\alpha}\norm{U^*v}_{\ell_2}^2
 \ge\frac{1}{4(1+\alpha)}\ge\frac18 .
\end{equation}
The identity \(G^*U=\diag(D_i)_{i\in\mathbb N}\) from
\eqref{dual-grad} gives
\(U\diag(D_i^{-1})_{i\in\mathbb N}G^*=I\).
Expanding the left-hand side using \eqref{grad} and \eqref{Ah}, we obtain
\[
 I=U\diag\left(\frac{1-\alpha t_i^2 b_i}{D_i}\right)_{i\in\mathbb N}U^*
       +\alpha(AB+h\otimes v).
\]
The first operator on the right-hand side is self-adjoint, and \(I=I^*\).
Since \(\alpha>0\), we conclude that \(AB+h\otimes v=BA+v\otimes h\).
Together with \eqref{trace}, this proves \eqref{commutator}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\textup{(i)}]
It suffices to construct the required norm on a separable
infinite-dimensional Hilbert space over \(\F\), since all such spaces
over the same scalar field are linearly isometric.

\medskip\noindent
\textit{Step 1. Construction of the norm.}
Take \(\delta=10^{-3}\) and let \(\mu\) be the probability measure
on \((-1,1)\) defined by
\begin{equation}\label{mu}
 \dd\mu(s)=
 \left(\frac{1-\delta^4}{2\delta}\chi_{[-\delta,\delta]}(s)
       +\frac{3\delta^4}{2}(1-|s|)^2\right)\dd s .
\end{equation}
Put \(H=L_2((-1,1),\mu;\F)\), let \(v(s)=1\) for \(s\in(-1,1)\),
and define \(B\in B(H)\) by
\[
 (Bx)(s)=sx(s),\qquad
 \forall x\in H,\ \text{for \(\mu\)-a.e. }s\in(-1,1).
\]
The measure \(\mu\) is symmetric and has total mass \(1\), whence
\[
 \norm{v}_H=1,\qquad B=B^*,\qquad
 \norm{B}_{B(H)}\le1,\qquad \ip{Bv}{v}_H=\int_{-1}^1s\dd\mu(s)=0 .
\]
For each \(0<\alpha\le1/100\), Lemma~\ref{normlemma}, applied to the
above \(H,v,B,\alpha\), ensures that the norm \(q\) from \eqref{q}
is uniformly convex, uniformly smooth, real analytic outside zero,
and satisfies \eqref{bounds}. We prove that \((H,q)\) admits no
complete Auerbach system.

Suppose, to the contrary, that such a system exists. Since \(H,v,B,\alpha\)
satisfy the hypotheses of Lemma~\ref{commlemma}, we obtain the sequence
\((u_i)_{i\in\mathbb N}\), the numbers \(t_i,b_i,D_i\), the invertible
operator \(U\) and the pair \(A,h\) given in that lemma. In particular,
\eqref{riesz}, \eqref{Ah}, \eqref{commutator} and \eqref{trace} hold.

\medskip\noindent
\textit{Step 2. Representation of the integral kernel of \(A\).}
To apply Lemma~\ref{representation}, define
\[
 k(s)=\left(\frac{t_i u_i(s)}{\sqrt{D_i}}\right)_{i\in\mathbb N},
 \qquad\text{for \(\mu\)-a.e. }s\in(-1,1).
\]
By \eqref{trace} and Tonelli's theorem,
\begin{equation}\label{knorm}
 \int_{-1}^1\norm{k(s)}_{\ell_2}^2\dd\mu(s)
  =\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}\norm{u_i}_H^2
  =\tr A<\infty.
\end{equation}
In particular, \(k\in L_2(\mu;\ell_2)\). For
\(\mu\times\mu\)-almost every \((s,t)\in(-1,1)^2\), the integral kernel
of \(A\) is given by
\[
 K(s,t)=\ip{k(s)}{k(t)}_{\ell_2}
       =\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}u_i(s)\overline{u_i(t)}.
\]
Indeed, by Cauchy--Schwarz the series converges absolutely almost
everywhere and its partial sums are bounded in modulus by
\(\norm{k(s)}_{\ell_2}\norm{k(t)}_{\ell_2}\), which belongs to
\(L_2(\mu\times\mu)\) by \eqref{knorm}. Dominated convergence and
\eqref{Ah} identify \(K\) as the kernel of \(A\).
Since \(B\) is multiplication by \(s\) and \(v=1\), equality of the
Hilbert--Schmidt kernels in \eqref{commutator} gives
\begin{equation}\label{kernel}
 (s-t)\ip{k(s)}{k(t)}_{\ell_2}=h(s)-\overline{h(t)},
 \qquad\text{for \(\mu\times\mu\)-a.e. }(s,t)\in(-1,1)^2.
\end{equation}

The density in \eqref{mu} is bounded below on each compact subinterval
of \((-1,1)\) by the positive second summand. Moreover,
\(k\in L_2(\mu;\ell_2)\) by \eqref{knorm}, \(h\in H=L_2(\mu)\) by
\eqref{Ah}, and \eqref{kernel} is the identity \eqref{kernel-hyp} with
\(\oo=\ell_2\). Applying Lemma~\ref{representation}, we obtain a Hilbert
space \(\mathcal K\) containing an isometric copy of \(\ell_2\),
a self-adjoint contraction \(R\in B(\mathcal K)\), \(\xi\in\mathcal K\)
and \(c\in\R\) such that, for \(\mu\)-almost every \(s\in(-1,1)\),
\begin{equation}\label{applied-rep}
 k(s)=(I-sR)^{-1}\xi,\qquad
 h(s)=c+s\ip{(I-sR)^{-1}\xi}{\xi}_{\mathcal K}.
\end{equation}
Here and below, \(k\) is identified with its image in \(\mathcal K\).

\medskip\noindent
\textit{Step 3. Lower and upper estimates for \(\norm{h}_H\).}
Put \(m=\norm{Bv}_H\) and \(r=\norm{\xi}_{\mathcal K}\).
We will prove that
\[
 \frac14 r^2\delta\le\norm{h}_H\le14r\delta^2,\qquad r\ge\frac14 .
\]
Since \(\delta=10^{-3}\), the inequalities would imply
\(1/4\le r\le56\delta<1/4\).

We first record two estimates for the measure \(\mu\). From \eqref{mu},
\begin{align*}
 \frac{(1-\delta^4)\delta^2}{3}
 &\le m^2=\int_{-1}^1s^2\dd\mu(s)
 \le\frac{\delta^2}{3}+\delta^4,\\
 \int_{-1}^1\frac{s^4}{(1-|s|)^2}\dd\mu(s)
 &\le\frac{\delta^4}{(1-\delta)^2}
     +\frac{3\delta^4}{2}\int_{-1}^1s^4\dd s
 \le9\delta^4 .
\end{align*}
As \(\delta=10^{-3}\), these estimates give
\begin{equation}\label{moments}
 \frac{\delta}{2}\le m\le\delta,\qquad
 \left\|\frac{s^2}{1-|s|}\right\|_{L_2(\mu)}\le3\delta^2 .
\end{equation}

Since \(R=R^*\) and \(\norm{R}_{B(\mathcal K)}\le1\),
\[
 (I-sR)^{-1}\ge\frac{1}{1+|s|}I\ge\frac12 I,
 \qquad \forall s\in(-1,1).
\]
By \eqref{applied-rep} and symmetry of \(\mu\),
\begin{align*}
 \ip{h}{Bv}_H
 &=\int_{-1}^1\left(cs+s^2
             \ip{(I-sR)^{-1}\xi}{\xi}_{\mathcal K}\right)\dd\mu(s)\\
 &\ge\frac12r^2\int_{-1}^1 s^2\dd\mu(s)
 =\frac12r^2 m^2 .
\end{align*}
Thus Cauchy--Schwarz and \eqref{moments} yield
\begin{equation}\label{lower}
 \norm{h}_H\ge\frac12 r^2m\ge\frac14r^2\delta .
\end{equation}

For the upper estimate, using \eqref{applied-rep} we get
\[
 \norm{k(s)-\xi}_{\mathcal K}
 =|s|\norm{(I-sR)^{-1}R\xi}_{\mathcal K}
 \le r\frac{|s|}{1-|s|},
 \qquad\text{for \(\mu\)-a.e. }s\in(-1,1).
\]
Since \(|s|/(1-|s|)=|s|+s^2/(1-|s|)\), \eqref{moments} gives
\begin{align}
 \norm{k-\xi}_{L_2(\mu;\mathcal K)}
 &\le r(m+3\delta^2)\le2r\delta, \notag\\
 \norm{s(k-\xi)}_{L_2(\mu;\mathcal K)}
 &\le3r\delta^2. \label{variation}
\end{align}
In particular,
\[
 \norm{k}_{L_2(\mu;\mathcal K)}
 \le\norm{k-\xi}_{L_2(\mu;\mathcal K)}+r
 \le(1+2\delta)r .
\]
Since the embedding defining \(\mathcal K\) is isometric, from
\eqref{knorm} and \eqref{trace} we obtain
\[
 \frac18\le\tr A=\norm{k}_{L_2(\mu;\mathcal K)}^2
 \le(1+2\delta)^2r^2\le2r^2 .
\]
Hence \(r\ge1/4\).

It remains to estimate \(\norm{h}_H\) by means of \eqref{Ah}.
Let \(P=I-v\otimes v\), the orthogonal projection of \(H\) onto
\(v^\perp\), and let \(\bar k=\int_{-1}^1k(s)\dd\mu(s)\).
As \(\mu\) is a probability measure, subtraction of \(\bar k\) minimizes
the distance to constant functions in \(L_2(\mu;\mathcal K)\).
Moreover, Cauchy--Schwarz gives
\(\norm{\bar k-\xi}_{\mathcal K}\le\norm{k-\xi}_{L_2(\mu;\mathcal K)}\).
Using the coordinates of \(k\) before embedding into \(\mathcal K\),
we have \((Pu_i)(s)=u_i(s)-t_i\) for \(\mu\)-almost every \(s\in(-1,1)\),
and so
\begin{align}
 \left(\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}\norm{Pu_i}_H^2\right)^{1/2}
 &=\norm{k-\bar k}_{L_2(\mu;\mathcal K)}
 \le\norm{k-\xi}_{L_2(\mu;\mathcal K)}
 \overset{\eqref{variation}}{\le}2r\delta, \label{Pu}\\
 \left(\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}\norm{BPu_i}_H^2\right)^{1/2}
 &=\norm{s(k-\bar k)}_{L_2(\mu;\mathcal K)} \notag\\
 &\le\norm{s(k-\xi)}_{L_2(\mu;\mathcal K)}
      +m\norm{\bar k-\xi}_{\mathcal K}\notag\\
 &\overset{\eqref{variation}}{\le}3r\delta^2+2mr\delta
 \overset{\eqref{moments}}{\le}5r\delta^2. \label{BPu}
\end{align}
For every \(i\in\mathbb N\), since \(u_i=Pu_i+t_iv\),
\(\ip{Bv}{v}_H=0\) and \(0\le t_i\le1\), we obtain
\begin{align*}
 |b_i|
 &=|\ip{BPu_i}{u_i}_H+t_i\ip{Bv}{Pu_i}_H|\\
 &\le\norm{BPu_i}_H+m\norm{Pu_i}_H .
\end{align*}
It follows from Minkowski's inequality that
\begin{align*}
 \left(\sum_{i=1}^{\infty}\frac{t_i^2|b_i|^2}{D_i}\right)^{1/2}
 &\le
 \left(\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}\norm{BPu_i}_H^2\right)^{1/2}
 +m\left(\sum_{i=1}^{\infty}\frac{t_i^2}{D_i}\norm{Pu_i}_H^2\right)^{1/2}\\
 &\overset{\eqref{Pu},\,\eqref{BPu}}{\le}5r\delta^2+2mr\delta
 \overset{\eqref{moments}}{\le}7r\delta^2 .
\end{align*}
Finally, \(h=U((b_i t_i/D_i)_{i\in\mathbb N})\) by \eqref{Ah},
\(D_i\ge1-\alpha\) for every \(i\in\mathbb N\), and
\(\norm{U}_{B(\ell_2,H)}\le\sqrt2\) by \eqref{riesz}. Hence
\begin{align}
 \norm{h}_H
 &\le\norm{U}_{B(\ell_2,H)}
       \left(\sum_{i=1}^{\infty}\frac{t_i^2|b_i|^2}{D_i^2}\right)^{1/2}
 \notag\\
 &\le\frac{\sqrt2}{\sqrt{1-\alpha}}
       \left(\sum_{i=1}^{\infty}\frac{t_i^2|b_i|^2}{D_i}\right)^{1/2}
 \le14r\delta^2 . \label{upper}
\end{align}
Combining \eqref{lower} and \eqref{upper} with \(r\ge1/4\), we get
\[
 \frac14\le r\le56\delta=0.056,
\]
a contradiction. Therefore \((H,q)\) admits no complete Auerbach system.

Given \(\varepsilon>0\), choose
\[
 0<\alpha\le
 \min\left\{\frac1{100},\frac{(1+\varepsilon)^2-1}{(1+\varepsilon)^2+1}\right\}
\]
and put \(p=q/\sqrt{1-\alpha}\). By \eqref{bounds},
\[
 \norm{x}_H\le p(x)
 \le\left(\frac{1+\alpha}{1-\alpha}\right)^{1/2}\norm{x}_H
 \le(1+\varepsilon)\norm{x}_H,\qquad \forall x\in H.
\]
A complete Auerbach system for \(p\) would give one for \(q\) by reciprocal
rescaling of its vectors and functionals. Since scalar multiplication
of a norm preserves the geometric properties in Lemma~\ref{normlemma},
the proof is complete.
\end{proof}

\section{Proof of Theorem~\ref{main}\textup{(ii)}}

We now construct a norm on \(c_0\) by adding a sum of absolute values of
coordinate functionals and a strictly convex term to the supremum norm.
The following construction gives the bound \(1+\varepsilon\) for every
\(\varepsilon>0\), thereby improving the bound \(2+\varepsilon\) in
\cite[Theorem~4.1(i)]{C}. The essential point is that changing a
sufficiently late coordinate of a fixed vector in \(c_0\) leaves its
supremum norm unchanged in a neighborhood of that vector.

We index the coordinates of \(c_0\) and \(\ell_2\) in this section by
\(0,1,2,\ldots\). Let \((e_n)_{n\ge0}\subseteq c_0\) and
\((e_n^*)_{n\ge0}\subseteq c_0^*\) denote the unit vectors and their
coordinate functionals.

\begin{proof}[Proof of Theorem~\ref{main}\textup{(ii)}]
Fix \(\varepsilon>0\), put \(\lambda=\varepsilon/5\), and define the
bounded injective operator \(T:c_0\to\ell_2\) by
\[
 (Tx)_n=2^{-n-1}x_n,\qquad \forall x=(x_n)_{n\ge0}\in c_0,\ n\ge0.
\]
For every \(x\in c_0\), define
\begin{equation}\label{c0}
 p(x)=\norm{x}_{c_0}+
 \lambda\left(2|x_0|+\sum_{n=1}^{\infty}2^{-n}|x_0+x_n|
                          +\norm{Tx}_{\ell_2}\right).
\end{equation}
Since
\begin{align*}
 \norm{Tx}_{\ell_2}^2
 &=\sum_{n=0}^{\infty}2^{-2n-2}|x_n|^2
 \le\norm{x}_{c_0}^2\sum_{n=0}^{\infty}2^{-2n-2}
 \le\norm{x}_{c_0}^2,\\
 2|x_0|+\sum_{n=1}^{\infty}2^{-n}|x_0+x_n|
 &\le\left(2+2\sum_{n=1}^{\infty}2^{-n}\right)\norm{x}_{c_0}
 =4\norm{x}_{c_0},
\end{align*}
the series in \eqref{c0} converges and \(p\) is a norm satisfying
\[
 \norm{x}_{c_0}\le p(x)\le(1+5\lambda)\norm{x}_{c_0}
       =(1+\varepsilon)\norm{x}_{c_0},\qquad \forall x\in c_0 .
\]
To see strict convexity, let \(x,y\in c_0\) with \(p(x)=p(y)=1\)
and suppose \(p((x+y)/2)=1\). Equality must then hold in the triangle
inequality for every summand in \eqref{c0}, in particular
\[
 \norm{Tx+Ty}_{\ell_2}=\norm{Tx}_{\ell_2}+\norm{Ty}_{\ell_2}.
\]
Since \(\ell_2\) is strictly convex and \(T\) is injective, there is a
positive scalar \(\theta\) such that \(x=\theta y\). The equality
\(p(x)=p(y)=1\) gives \(\theta=1\), so \(x=y\).

Suppose that \((x_i,f_i)_{i\in\mathbb N}\) is a complete Auerbach
system for \((c_0,p)\). We first note that
\begin{equation}\label{weakstar}
 f_i\xrightarrow{w^*}0\quad\text{in }c_0^* .
\end{equation}
Indeed, given \(z\in c_0\) and \(\gamma>0\), choose
\(u\in\spanlin\{x_1,\ldots,x_N\}\) for some \(N\in\mathbb N\) with
\(p(z-u)<\gamma\). Since \(p^*(f_i)=1\) and \(f_i(u)=0\) for all \(i>N\),
\[
 |f_i(z)|=|f_i(z-u)|\le p(z-u)<\gamma,\qquad \forall i>N.
\]
This proves \eqref{weakstar}.

\medskip\noindent
\textit{Step 1. The functional \(e_0^*\) belongs to the finite linear span
of the \(f_i\).}
Put \(J=\{i\in\mathbb N:e_0^*(x_i)\ne0\}\). By completeness of the
system, \(J\ne\varnothing\). Multiplying \(x_i\) by a suitable scalar
of modulus one and \(f_i\) by its inverse, we may assume
\(c_i=e_0^*(x_i)>0\) for \(i\in J\). We retain the same notation
for the normalized pairs. For every \(i\in J\) and \(t\in(0,c_i)\),
\begin{align*}
 \norm{x_i-te_0}_{c_0}&\le\norm{x_i}_{c_0},\\
 \norm{T(x_i-te_0)}_{\ell_2}^2
 &=\norm{Tx_i}_{\ell_2}^2-\tfrac14c_i^2+\tfrac14(c_i-t)^2
 \le\norm{Tx_i}_{\ell_2}^2 .
\end{align*}
Since \(p(x_i)=p^*(f_i)=1\), \eqref{c0} gives
\begin{align*}
 1-t\re f_i(e_0)
 &\le p(x_i-te_0)\\
 &\le p(x_i)-2\lambda t+\lambda t\sum_{n=1}^{\infty}2^{-n}
 =1-\lambda t,\qquad \forall i\in J,\ 0<t<c_i .
\end{align*}
Consequently
\(\re f_i(e_0)\ge\lambda>0\) for every \(i\in J\).
By \eqref{weakstar}, \(J\) is finite.
Since the continuous linear functionals \(e_0^*\) and
\(\sum_{i\in J}c_i f_i\) coincide on the dense linear span of
\(\{x_i:i\in\mathbb N\}\), biorthogonality yields
\begin{equation}\label{finite}
 e_0^*=\sum_{i\in J}c_i f_i.
\end{equation}

\medskip\noindent
\textit{Step 2. A contradiction to \eqref{finite}.}
It suffices to find \(n\ge1\) such that
\(\re f_i(e_n)>0\) for every \(i\in J\), since then \eqref{finite} gives
\[
 0=\re e_0^*(e_n)=\sum_{i\in J}c_i\re f_i(e_n)>0 .
\]
For \(i\in J\) write \(x_i(n)=e_n^*(x_i)\) for \(n\ge0\).
Since \(J\) is finite, \(x_i\in c_0\) and \(c_i>0\) for every \(i\in J\),
there exists \(N\ge1\) such that
\[
 |x_i(n)|<\frac{c_i}{2},\qquad \forall i\in J,\ n\ge N.
\]
For each \(i\in J\), \(n\ge N\) and real \(s\) with \(|s|<c_i/2\), we have
\[
 |x_i(n)+s|<c_i\le\norm{x_i}_{c_0},
 \qquad
 \norm{x_i+se_n}_{c_0}=\norm{x_i}_{c_0}.
\]
Also \(c_i+x_i(n)\ne0\) and \(Tx_i\ne0\).
The function \(s\mapsto p(x_i+se_n)\) is therefore differentiable at
\(s=0\), because only the \(n\)-th summand in the sum in \eqref{c0}
depends on \(s\). Since
\[
 1+s\re f_i(e_n)\le p(x_i+se_n),\qquad
 p(x_i)=1,\qquad \forall s\in\R,
\]
the derivative at zero is \(\re f_i(e_n)\). Differentiating \eqref{c0}
and using the formula for \(T\), we obtain, for every \(i\in J\) and
\(n\ge N\),
\begin{align*}
 \re f_i(e_n)
 &=\lambda 2^{-n}\frac{\re(c_i+x_i(n))}{|c_i+x_i(n)|}
    +\lambda\frac{2^{-2n-2}\re x_i(n)}{\norm{Tx_i}_{\ell_2}},\\
 \frac{\re f_i(e_n)}{\lambda 2^{-n}}
 &=\frac{\re(c_i+x_i(n))}{|c_i+x_i(n)|}
    +\frac{2^{-n-2}\re x_i(n)}{\norm{Tx_i}_{\ell_2}}
 \xrightarrow[n\to\infty]{}1 .
\end{align*}
As \(J\) is finite, there exists \(n\ge N\) such that
\(\re f_i(e_n)>0\) for every \(i\in J\), contradicting \eqref{finite}.
This proves Theorem~\ref{main}\textup{(ii)}.
\end{proof}

If strict convexity is not required, the term \(\norm{Tx}_{\ell_2}\)
can be omitted in \eqref{c0}. With \(\lambda=\varepsilon/4\), the remaining
terms define a norm satisfying the bounds in Theorem~\ref{main}\textup{(ii)}.
The proof of nonexistence is unchanged except that the term arising
from \(T\) is absent in the derivative in Step~2.

	\section*{AI statement}
	 This work grew out of mathematical
	discussions between the authors and \mbox{OpenAI}'s GPT-6.3 Astra.

\end{document}